\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[margin=.82in,top=.62in,bottom=.62in]{geometry}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{liresult}{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\FPdim}{FPdim}

\renewcommand{\Vec}{\operatorname{Vec}}

\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\Fib}{\mathrm{Fib}}

\newcommand{\cC}{\mathcal C}

\numberwithin{equation}{section}
\allowdisplaybreaks
\definecolor{ink}{RGB}{13,67,115}
\usepackage[colorlinks=true,allcolors=ink,linktoc=page]{hyperref}
\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 2},
 pdfauthor={Sébastien Palcoux},
 pdfsubject={AI-assisted. Complete human verification is pending.}}
\title[Grothendieck rings of rank 2]{Grothendieck rings of complex fusion categories: rank 2}
\author{S\'ebastien Palcoux}
\date{}
\dedicatory{\normalfont\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{multicol}
\makeatletter
\newcommand{\compactcontents}{%
  \begingroup
  \small
  \par\medskip\centerline{\normalfont\small\bfseries\contentsname}%
  \setlength{\columnsep}{18pt}%
  \setlength{\multicolsep}{6pt}%
  \renewcommand{\l@section}{\@tocline{1}{0pt}{0pt}{2.2em}{}}%
  \begin{multicols}{2}\@input{\jobname.toc}\end{multicols}%
  \if@filesw
    \newwrite\tf@toc
    \immediate\openout\tf@toc=\jobname.toc\relax
  \fi
  \endgroup
}
\makeatother
\begin{document}
\begin{abstract}
We derive Ostrik's based-ring classification in rank two from
a general criterion for spherical descent. The second indicator gives the
golden ratio as the sharp upper bound for the
Frobenius--Perron dimension of the nonunit simple. We compute all higher Frobenius--Schur
indicators and show that a quadratic polynomial in the first
five distinguishes the four tensor categories.
\end{abstract}
\maketitle
\compactcontents

\section{Two simple classes}
Let $\cC$ be a fusion category over $\C$ \cite{EGNO}. In rank two the only simple $X$
besides the unit $\one$ is self-dual, so $X^2=\one+nX$ with
$n\in\Z_{\ge0}$. Every such rule defines a fusion ring.
Write $\tau$ for the unit coefficient and $W_j=\one+X^j$.

\begin{liresult}[Descent and variance {\cite[Proposition~5.19 and (6.25)]{LI}}]\label{li:descent}
Every rank-two fusion category has a pseudo-unitary Galois conjugate.
In its positive spherical structure, where dimensions equal
Frobenius--Perron dimensions, the second Frobenius--Schur indicator
of $X$ satisfies
\[
 u^2(u^2-2)\le u\nu_2(X)\le u,\qquad u=\FPdim X .
\]
\end{liresult}

\begin{theorem}[Ostrik {\cite{O2}}]\label{main}
A rank-two fusion category admits a spherical structure. Its based
ring is one of the following two rings. Both have unitary models.
\[
\begin{array}{lccccc}
\toprule
\text{Model}&X^2&\FPdim X&\FPdim\cC&\tau(W_3)&\tau(W_4)\\
\midrule
\Vec_{\Z/2}&\one&1&2&1&2\\
\Fib&\one+X&(1+\sqrt5)/2&(5+\sqrt5)/2&2&3\\
\bottomrule
\end{array}
\]
\end{theorem}

Indeed $\tau(W_3)=1+n$, $\tau(W_4)=2+n^2$ and
$\tau(W_1^3)=4+n$ is the sum of all structure constants.
Thus the theorem gives a test for categorifiability, $\tau(W_3)\le2$.
Degree three is minimal since in lower degrees the unit coefficients
of products of power sums are independent of $n$.
We prove the ring list independently of the classification up to
tensor equivalence in \cite{O2}.

\begin{proof}[Proof of Theorem~\ref{main}]
Pass to the conjugate of Lemma~\ref{li:descent}. Its spherical
structure transports back to $\cC$ and the coefficient $n$ is unchanged.
Since $u^2=1+nu$, dividing the indicator bound by $u$ gives
\[
            0\ge u^3-2u-1=(u+1)(u^2-u-1)=(u+1)(n-1)u .
\]
Thus $n\le1$. Conversely $\Z/2$-graded vector spaces and the
even part of $\mathrm{SU}(2)_3$ realize the two rows. In the latter
the label $2$ squares to $0\oplus2$ \cite[\S5.3.2]{RSW}.
\end{proof}

\section{The center and the indicators}

Fix any spherical structure on $\cC$ and put $t=\dim X$, so
$t^2=1+nt$. Let $F:Z(\cC)\to\cC$ be the forgetful functor
from the left center \cite[\S2]{NS} and $I$ its right adjoint. By
$FI(V)=V\oplus XVX$ \cite[Proposition~2.4]{O3}, the Gram matrix
of $I(\one),I(X)$ under $\langle U,V\rangle=\dim\operatorname{Hom}(U,V)$ is
$\left(\begin{smallmatrix}2&n\\n&n^2+2\end{smallmatrix}\right)$.
Hence $I(\one)=\one+A$ with $A$ simple. By adjunction $I(X)$
contains no unit and $n$ copies of $A$, leaving squared norm two,
so $I(X)=nA+B+C$ with $B,C$ distinct new simples.
Every central simple occurs since its image is nonzero. This
recovers the restriction table of \cite[Lemma~2.1]{O2}.
\[
 \begin{array}{c|cccc}
 Y&\one&A&B&C\\ \hline
 FY&\one&\one+nX&X&X\\
 \theta_Y&1&1&\beta&\gamma
 \end{array}
\]
The twists are roots of unity \cite[Corollary~8.18.2(i)]{EGNO},
\cite[Theorem~5.5]{NS}.
The twist is trivial on $I(\one)$ and has trace zero on $I(X)$
\cite[Theorem~2.5]{O3}. Since $\dim A=t^2$ we obtain
\[
 0=nt^2+(\beta+\gamma)t,\qquad \beta+\gamma=-nt.
\]
\subsection*{Higher indicators}
For every $j\ge1$, \cite[Theorem~4.1]{NS} gives
\[
  (1+t^2)\nu_j(X)=nt^2+t(\beta^j+\gamma^j).
\]
For $n=1$ put $u=(1+\sqrt5)/2$. The sum $\beta+\gamma=-t$ is real and nonzero,
so the twists are conjugate. They are $e^{\pm4\pi i/5}$ for
$t=u$ and $e^{\pm2\pi i/5}$ for $t=1-u$. Substitution gives
$\nu_j(X)=t,0,1$ for $j\equiv0,\pm1,\pm2\pmod5$, respectively.

For $n=0$ the twists satisfy $\gamma=-\beta$. In a skeletal
model with strict unit, let $\omega$ be the associator on
$(X,X,X)$. The pentagon gives $\omega^2=1$ and either sign works.
If the half-braiding of $B$ with $X$ is $z$, its hexagon on
$X^2=\one$ gives $1=z^2\omega$. Since $F(B^2)=\one$, either
$B^2=\one$ or $B^2=A$. Balancing gives
$1=\theta_{B^2}=\beta^2z^2$
\cite[(8.32)]{EGNO}. Thus $\beta^2=\omega$,
$\nu_{2r}(X)=t\omega^r$ and $\nu_{2r-1}(X)=0$ for $r\ge1$.

It follows that the number
\[
 J(X)=t\nu_2(X)=\nu_2(X)\nu_4(X)+\nu_5(X)
\]
is independent of the spherical structure. It is $\omega$ for $n=0$
since $t^2=1$. For $n=1$ it is $t$, and the pivot is unique since
$X\subset X^2$ forces every tensor automorphism of the identity to be
trivial. Both roots occur by Galois conjugation. Thus $J(X)$ distinguishes
the four $\C$-linear tensor equivalence classes of \cite{O2}.

To distinguish all four classes by a polynomial in the indicators of $X$
alone, independently of the pivot, order five and degree two are minimal. The nonpointed cases
agree through order four. In either pointed category twisting by the
grading sign preserves sphericality and negates every indicator of $X$.
Thus any invariant affine expression has its constant value on both.

\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work (Grant~12471031).

\par\smallskip
{\footnotesize\noindent\textsc{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:} \href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}
\end{document}